\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=.87in,vmargin=.91in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\ifdefined\XeTeXversion
\DeclareFontShape{TU}{lmr}{m}{it}{<->"[lmroman10-italic]:mapping=tex-text"}{}
\fi
\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue,
pdfauthor={Abhishek Anand},
pdftitle={Exponential quantum advantage in one-way communication for a total Boolean function}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\gl}{\mathrm{GL}_2(F)}
\begin{document}
\begin{center}
{\Large\bfseries Exponential quantum advantage in one-way communication\\[2pt]
for a total Boolean function\par}
\vspace{.65em}
{\large Abhishek Anand\par}
{\small California Institute of Technology, Pasadena, CA, USA\par}
\medskip
\fbox{\parbox{.89\linewidth}{\small\raggedright
\textbf{Note.} The proof grew out of a series of exchanges with OpenAI's
GPT-6.2-Astra. The model developed the argument, formalized the main
theorem in Lean, and drafted the manuscript. We are still working through
parts of the proof and preparing a human-written exposition.}}
\end{center}
\begin{abstract}
We construct a total Boolean function on $n$ bits per party that Alice
and Bob can compute with bounded error using one message of $O(\log n)$
qubits and no shared entanglement. Any classical one-way protocol
achieving the same error bound requires $\Omega(\sqrt{n/\log n})$ bits,
even with shared randomness.
\end{abstract}

\section{Introduction}
Alice holds $x$, Bob holds $y$, and Alice sends Bob one message.
Bob must output $f(x,y)$ with probability at least $2/3$ for every
pair $(x,y)$. Write $R^1(f)$ for the least fixed message length in
bits with public randomness and $Q^1(f)$ for the least fixed length
in qubits without shared entanglement.

In 2000, Klauck \cite{kla} asked whether a total function could have
an efficient quantum one-way protocol while requiring large randomized
one-way communication. In 2004, Aaronson \cite[Section~6]{aar} asked
whether the two complexities are polynomially related for every total
Boolean function. We give an exponential separation.

\begin{theorem}\label{thm}
For every sufficiently large $n$, there is a total Boolean function
$f:\{0,1\}^n\times\{0,1\}^n\to\{0,1\}$ such that
\[
                Q^1(f)=O(\log n)
    \qquad\text{and}\qquad
                R^1(f)=\Omega\big(\sqrt{n/\log n}\big).
\]
\end{theorem}

A two-message randomized protocol uses only $O(\log n)$ classical bits. Gavinsky previously obtained a quadratic one-way separation~\cite{gav1}.
With a quantum message followed by a classical reply, he obtained an
exponential separation even against classical protocols with arbitrarily
many rounds~\cite{gav2}.

\section{The function}
Suppose Alice holds two polynomials $X,Y$ and Bob wants to test
$X+LY=Z$ for polynomials $L,Z$ of his choice. Alice can send
$X(v)$ and $Y(v)$ at a shared random point $v$. Over a sufficiently
large field, testing the identity at $v$ gives small error.
Now let Bob choose an invertible linear map $g$ and replace $Y(v)$
by $Y(gv)$. Alice knows $v$ but no longer knows where Bob needs $Y$.

Let $k$ be a sufficiently large power of two, $a=k-1$, and
$F=\F_q$ with $q=k^2$. Write $S_d$ for the space of homogeneous
polynomials (forms) of degree $d$ in two variables over $F$.
Alice receives $X\in S_{2a}$ and $Y\in S_a$. Bob receives
$g\in F^{2\times2}$, $L\in S_a$ and $Z\in S_{2a}$. For invertible
$g$ and nonzero $L$, define
\[
              f_k((X,Y),(g,L,Z))=[\,X+L(Y\circ g)=Z\,].
\]
Here $(Y\circ g)(v)=Y(gv)$ and the brackets test equality as
polynomials. If $g$ is singular or $L=0$, set $f_k=0$.

Bob can reject a singular $g$ or zero $L$ locally. Otherwise he can
send the four entries of $g$, and Alice can reply with $X(v)$ and $Y(gv)$
at a uniform public point $v\in F^2$. This test costs six field elements
and has error at most $2a/q$ by Schwartz--Zippel. The quantum protocol
lets Alice send first and Bob choose the pairing afterward.

\subsection{The quantum protocol}
\begin{lemma}\label{quantum}
$Q^1(f_k)=O(\log k)$.
\end{lemma}
\begin{proof}
Alice uses the quantum fingerprint encoding of~\cite{bcwdw} for each
polynomial's evaluation table.
As in Hidden Matching~\cite{bjk}, the encoding lets Bob choose which
coordinates to pair. Alice sends two copies of
\[
 \frac1{\sqrt{2q^2}}\sum_{v\in F^2}
 |v\rangle\big(|0\rangle|X(v)\rangle+|1\rangle|Y(v)\rangle\big).
\]
Bob rejects if $g$ is singular or $L=0$. On each copy he relabels the point on
branch $1$ by $g^{-1}$ and measures the point register. Its outcome
$v$ is uniform. If $L(v)=0$ this copy passes. Otherwise he applies
$y\mapsto Z(v)-L(v)y$ on branch $1$ and measures the branch qubit
in the Hadamard basis. Just before this measurement, the remaining registers are in the state
\[
 \tfrac{1}{\sqrt{2}}\bigl(|0\rangle|X(v)\rangle+
                  |1\rangle|Z(v)-L(v)Y(gv)\rangle\bigr).
\]
The copy rejects on $|-\rangle$. Equal labels give $|+\rangle$ with
certainty. Unequal labels are orthogonal, so either outcome has probability $1/2$.

Write $\Delta=X+L(Y\circ g)-Z$. A copy rejects with probability
$\tfrac12\Pr_v[L(v)\Delta(v)\ne0]$. A true identity therefore always
passes. For a false identity, $L\Delta$ is nonzero of degree $3a$.
By Schwartz--Zippel and independence, the probability that both copies
pass is at most $(\tfrac12+3a/(2q))^2<1/3$ for large $k$.
Bob accepts exactly when both pass. The message uses $2\log_2(2q^3)$ qubits.
\end{proof}

\section{The classical lower bound}
Suppose Alice sends $X(v)$ and $Y(v)$ to help Bob check the identity
at a fixed point $v\ne0$. His check uses $Y(gv)$, and a random $g$
usually sends $v$ to a different line, where a random $Y$ takes an
independent value. Could Alice instead send a checksum that tests the
identity without revealing any individual value? We show that with
$o(\sqrt k)$ bits Bob can barely distinguish the correct $Z$ from an
independent random polynomial.

\begin{lemma}\label{leak}
Draw $X\in S_{2a}$, $Y,L\in S_a$, and $g\in\gl$ independently and uniformly. Let
$W=X+L(Y\circ g)$, and let $U$ be independent and uniform on $S_{2a}$.
If $M=M(X,Y)$ is a $c$-bit message with $c=o(\sqrt k)$, then
\[
       \TV\big((M,g,L,W),(M,g,L,U)\big)=o(1)
\]
uniformly over encoders of that length. Here $\TV$ denotes total variation distance.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm} given Lemma~\ref{leak}]
Suppose a classical protocol uses $o(\sqrt k)$ bits along a subsequence.
Fix its coins. By the lemma its acceptance probabilities on $Z=W$ and
$Z=U$ differ by $o(1)$, uniformly in the coins. Yet $Z=W$ is a 1-input
unless $L=0$, and $Z=U$ is a 1-input with probability at most
$q^{-(2a+1)}$. Worst-case correctness requires a gap of at least
$1/3-o(1)$ after averaging the coins. Thus $R^1(f_k)=\Omega(\sqrt k)$.

Each form of degree $d$ has $d+1$ coefficients, so each input uses
$\Theta(k\log k)$ bits. Take the largest power of two $k$ for which
both inputs fit in $n$ bits and ignore the padding. Then
$k=\Theta(n/\log n)$ and Lemma~\ref{quantum} gives the upper bound.
\end{proof}

It remains to prove Lemma~\ref{leak}. An analogous bound for parities on
a random matching appears in~\cite{gkkrw}. Here we track what a
message reveals about polynomial residues, starting with the simplest
case of a value at one point.

\subsection{Which residues matter?}
Fixing $A(1,u)$ is the same as fixing $A$ modulo the linear form
$y-ux$. More generally, fixing a degree-$d$ form $A$ modulo a nonzero
degree-$t$ form $D$ specifies a coset of $D S_{d-t}$ in $S_d$.
The quotient has dimension $t$ for $t\le d+1$ (set $S_{-1}=0$), so the
residue specifies $t$ field coordinates. Thus a uniform form has a uniform
residue, and its residues modulo coprime factors are jointly uniform
as long as their degrees sum to at most $d+1$. We refer to this fact
as interpolation. Compatible residue assignments combine modulo the
lcm of their moduli and agree modulo the gcd.

A \emph{fiber} fixes one residue for each of two forms. Its cost is the sum of the degrees of the two moduli. The modulus
$1$ fixes nothing. We extend a fiber by taking multiples of its
moduli. The cost of the extension is the increase in total degree.

Choose an even $C\ge2c$ with $C\to\infty$ and $C=o(\sqrt k)$.
The next lemma says that if the weight on $(A,B)$ has little bias on
fibers of small cost, then the density of $A+LB$ is nearly constant
on average over $L$. We use degrees $a+b$ and $b$ because removing
fixed residues later lowers both degrees by the same amount.

\begin{lemma}\label{spread}
Let $a-C\le b\le a$ and take independent uniform $A\in S_{a+b}$,
$B\in S_b$. Give each pair weight $0\le w(A,B)\le2^C$. Suppose
$\E[w\mid J]\le 2\cdot3^s$ for every fiber $J$ of cost $s\le2C$,
including the unrestricted fiber. For uniform $L\in S_a$ independent
of $A,B$, let $w_L$ be the density of $A+LB$ under this weight,
relative to uniform on $S_{a+b}$. Its mass is $\E w$. Then
$\E_L\|w_L-\E w\|_1=o(1)$, uniformly in $b,w$, with the norm taken
under the uniform law.
\end{lemma}

In Appendix~\ref{app:mix} we average over $L$ and use the rank
characterization for Hankel matrices~\cite{elk} to reduce the estimate
to Fourier coefficients that depend on low-degree residues. We bound their
sum of squares by global hypercontractivity on product spaces~\cite{klm}.
Each term in the required moment depends on
residues of total degree at most $2C^2=o(k)$. Interpolation gives
that term the same expectation as under independent coordinates.

\subsection{Why two partitions suffice}\label{sec:partners}
A message can fix a residue exactly, so the mixing lemma need not apply
to a whole message class. The first partition puts strongly biased
residues into the fiber. If the fiber fixes $X$ modulo $D$, its missing
partner is $Y\circ g$ modulo the same $D$, and conversely. Fixing these
partners can introduce new biases. The second partition controls those
biases. Both partitions are chosen before $g$, so a missing partner
rarely overlaps a residue fixed by the second partition.

Appendix~\ref{app:parts} adapts the density-restoring partition
of~\cite[Lemma~5]{gpw} to residues. We use the following bounds.
Partition each message class into pieces,
discarding remainders of total probability at most $2^{-C/2}$ across
all classes. Fix one such piece, let
$\nu$ be uniform on it and let $P_0$ be uniform on its fiber. This
fiber costs at most $C$. We have $\nu\le2^C P_0$, and on any
extension $J$ of cost $s$, $\nu(J)\le2^sP_0(J)$.

The second partition discards at most $2^{-C}$ of the $\nu$-mass and
splits the rest into smaller pieces. Each lies on a fiber $H$ fixing at most
$2C\sqrt k$ extra coordinates. Its law $\mu$ satisfies
$\mu(J)\le K P_0(J\mid H)$ whenever intersecting $H$ with $J$ adds
at most $3C$ coordinates, where $K=2^{3C/\sqrt k}=1+o(1)$.

\paragraph{Revealing the partners.}
Work in the coordinates of $X$ and $Y\circ g$. Write $D_X,D_Y$ for
the moduli fixed by the first piece in these coordinates. Thus if $E$
was the modulus for $Y$, then $D_Y=E\circ g$. The two missing
residues are $Y\circ g\bmod D_X$ and $X\bmod D_Y$. Discard any
second piece whose fixed modulus on either form shares a factor with
the missing modulus on that form. In particular, if $D_X,D_Y$ share
a factor, all pieces are discarded. Let $\nu_g$ be the sum of the
surviving pieces with their original weights. The collision estimate
in Appendix~\ref{app:parts} gives $\E_g[1-\|\nu_g\|_1]=o(1)$.

\newpage
\paragraph{The overlap bound.} If $J$ specifies both missing residues and extends
the resulting fiber by $s\le2C$ further coordinates, then
\begin{equation}\label{overlap}
                    \nu_g(J)\le K3^s P_0(J).
\end{equation}
To see this, take a surviving piece on a fiber $H$ compatible with
$J$. The partners and the extension cost at most $C+s\le3C$, so the second
partition gives $\mu(J)\le K P_0(J\mid H)$. On each form, take the gcd
of the moduli specified by $J$ and $H$. Let $R$ be the pair of residues
that $J$ specifies modulo these gcds.
Write $|R|$ for its cost beyond the first fiber. No partner factor
occurs in this overlap, so those $|R|$ coordinates come from the
$s$ extra coordinates of $J$. Interpolation gives
$P_0(J\mid H)=P_0(J)/P_0(R)$, since the combined cost is at most
$2C\sqrt k+4C<k$. Pieces with the same overlap lie in $R$ and have
total weight at most $\nu(R)\le2^{|R|}P_0(R)$ by the first partition.
Summing over overlaps costs at most $3^s$. Indeed, if the extra factors of $J$
have degrees $e_1,\ldots,e_m$, counted with multiplicity on both
forms, then $\sum_R 2^{|R|}\le\prod_i(1+2^{e_i})\le3^s$.
This proves \eqref{overlap}.

\paragraph{Removing the conditioning.}
Fix $g$ with a surviving piece. Once both partners are specified,
$X$ and $Y\circ g$ are fixed modulo $D=D_XD_Y$, of degree $t\le C$.
Choose representatives $X_0,Y_0$ of these residues. Under $P_0$ on this fiber,
\[
       X=X_0+DA,\qquad Y\circ g=Y_0+DB,
\]
where $A\in S_{2a-t}$ and $B\in S_{a-t}$ are independent and uniform.
Use the density $w=d\nu_g/dP_0\le2^C$ on the fiber without
renormalizing. Fixing $A\bmod E$ is equivalent to fixing $X\bmod DE$,
and likewise for $B$. Thus \eqref{overlap} gives the hypothesis
of Lemma~\ref{spread} with $b=a-t$, since $K\le2$ for large $k$.
Taking $s=0$ in \eqref{overlap} gives $\E w\le K$ on every partner fiber.

On this fiber $W=X_0+LY_0+D(A+LB)$. For the current message, fix
arbitrary test sets $T_{g,L}\subseteq S_{2a}$ indexed by $g,L$.
Lemma~\ref{spread} bounds the weighted probability of $W\in T_{g,L}$ by $\E w$ times
its probability under $P_0$ on the same fiber, up to $o(1)$ averaged over $L$. Average over
the partners with their $P_0$ probabilities and restore the discarded mass to get
\[
   \Pr_{\nu,L}[W\in T_{g,L}]
     \le K\Pr_{P_0,L}[W\in T_{g,L}]+1-\|\nu_g\|_1+o(1).
\]
The partners are used only in the proof. Bob never receives them.

It remains to check the reference law. Since $D_X,D_Y$ are coprime,
$Y\circ g$ is uniform modulo $D_X$ under $P_0$. If $L$ is coprime
to $D_X$, multiplication by $L$ is bijective on these residues, so
$W\bmod D_X$ is uniform. The independent free coefficients of $X$
make $W$ uniform within each residue class. An exceptional $L$
occurs with probability at most $\deg D_X/q\le C/q$. Thus the test's
acceptance probability exceeds its probability under uniform output by at
most $(K-1)+KC/q+1-\|\nu_g\|_1+o(1)$.
For $g$ with no surviving piece the discarded mass alone suffices.
Average over $g$ and the first pieces, then add back the discarded
remainder. Each first piece determines $M$, so the resulting $o(1)$
bound holds for any choice of test sets indexed by $M,g,L$.
This proves Lemma~\ref{leak}.\hfill$\square$

\paragraph{Formal verification.}
The accompanying Lean development proves Theorem~\ref{thm} for every
sufficiently large $n$, using the two-copy protocol above. The theorem
is \emph{total\_boolean\_one\_way\_sqrt} in
\emph{OneWay/SqrtStatement.lean}. The proof uses explicit constants and
imports the product-space inequality from~\cite{buh}.

\clearpage
\appendix
\section{Mixing by a random multiplier}\label{app:mix}
To prove Lemma~\ref{spread}, we show that averaging over $L$ suppresses
the high-rank Fourier terms. The remaining terms depend on low-degree
residues. All norms and Fourier coefficients use uniform probability
unless a conditioning event is specified.
For $h\in S_{a+b}^*$ define $H_h:S_a\to S_b^*$ by
$H_h(L)(B)=h(LB)$, and write $r(h)=\operatorname{rank}H_h$.
Fix a nontrivial additive character $\chi:F\to\{1,-1\}$.
Then
\[
 \widehat w_L(h)=\E[w(A,B)\chi(h(A+LB))]
                =\widehat w(h,H_h(L)).
\]
Since $H_h(L)$ is uniform on its image for uniform $L$, Parseval gives
\begin{equation}\label{mix}
 \E_L\|w_L-\E w\|_2^2 =
 \sum_{h\ne 0} q^{-r(h)}\sum_{\ell\in\im H_h}|\widehat w(h,\ell)|^2 .
\end{equation}
If $w\le 2^C$, ranks above $C$ contribute at most $q^{-C}\|w\|_2^2
\le q^{-C}4^C$. At the other extreme, if $h(A)=A(v)$ at a nonzero $v$, then
$H_h(L)(B)=L(v)B(v)$, so $r(h)=1$. The next observation generalizes this example.

\begin{lemma}\label{rank}
If $r(h)=r\le C$, there is a nonzero $D\in S_r$ such that $h(A)$
depends only on $A\bmod D$ and $\ell(B)$ depends only on $B\bmod D$
for every $\ell\in\im H_h$.
\end{lemma}
\begin{proof}
In monomial bases, the $(i,j)$ entry of $H_h$ is
$h(x^{a+b-i-j}y^{i+j})$. Thus it depends only on $i+j$.
Since $r\le C<b+1$ and $b\le a$, the rank characterization
in~\cite[Corollary~2]{elk} gives a degree-$r$ homogeneous recurrence $D$.
This means $h(D S_{a+b-r})=0$. For $\ell=H_h(L)$ it also gives
$\ell(D B')=h(DLB')=0$ for every $B'\in S_{b-r}$.
\end{proof}

\paragraph{Residues as coordinates.}
We use the closed points of the projective line. A finite point is
a monic irreducible $P\in F[z]$, or equivalently the set of its
conjugate roots. The point at infinity has degree one.
At $P$, expand $A(1,z)$ in base $P$. The first $m$ digits specify
the residue modulo $P^m$. For example, the first digit at $P=z-u$ is
simply the value $A(1,u)$. Each digit is a polynomial of degree
less than $\deg P$, so it contributes $\deg P$ coordinates in $F$.
At infinity use the coefficients of $A(z,1)$ in ascending order.
Do the same for $B$, labeling each point by its form.

A \emph{prefix} contains an initial segment of whole digits at each
labeled point. By factorization, an assignment to a prefix of $s$
field coordinates is exactly a residue fiber of cost $s$.

\begin{proof}[Proof of Lemma~\ref{spread}]
Fix $1\le r\le C$. Factoring $D$ in Lemma~\ref{rank} shows that
each character at rank $r$ in \eqref{mix} is a product character
on a prefix of size $2r$, counting both forms. Distinct pairs
$(h,\ell)$ give distinct characters. We bound the Fourier mass of
\emph{all} product characters supported in such prefixes.

Write $V$ for the field coordinates occurring in prefixes of size
at most $2r$. They are individually uniform, but their full joint
law is far from a product. We will apply a product-space inequality to a polynomial whose
coefficients are computed under the true law of $V$. All norms of
this polynomial use independent uniform field coordinates. Its $C$th
moment transfers back because each term involves few coordinates.

Let $E$ be an assignment on a set $I$ of coordinates contained
in a prefix of size at most $2r$. Put $\rho=1/(16C)$ and define
\[
 G_E=\sum_\xi \rho^{|\xi|}\E[w\,\chi_\xi(V)\mid E]\,\chi_\xi .
\]
Sum over product characters supported outside $I$ for which
$I\cup\supp\xi$ fits in a prefix of size at most $2r$. Here
$|\xi|$ is the size of the support. The factor $\rho^{|\xi|}$
makes the family stable under taking derivatives.

Let $D_{i,v}$ subtract the mean in coordinate $i$ and then fix
that coordinate to $v$. If $i$ appears in $G_E$, character
orthogonality gives
\[
 D_{i,v}G_E=\rho\big(G_{E_v}-\E_u G_{E_u}\big),
 \qquad E_u=E\cap\{V_i=u\}.
\]
Indeed moving $i$ from the support to $I$ preserves admissibility,
and summing its nonconstant characters inserts
$q\mathbf1_{\{V_i=v\}}-1$. Interpolation makes $V_i$ uniform given
$E$. If $i$ does not appear the derivative is zero. Since
$2\rho\le1$, iteration bounds every restricted derivative by
$\max_E\|G_E\|_2$ in $L^2$. Choose a maximizing assignment $E$ and put $G=G_E$.

Let $T_\rho$ be the noise operator, multiplying each Fourier
coefficient by $\rho^{|\xi|}$. By global hypercontractivity
\cite[Definition 4.4 and Corollary 4.7(2)]{klm} with parameters
$(1,\|G\|_2)$, the derivative bound gives
\[
                         \|T_\rho G\|_C\le\|G\|_2 .
\]
The coordinates in each term of $(T_\rho G)^C$, together with $I$, fit
in a prefix of size at most $2rC\le2C^2<b+1$ for large $k$.
Given $E$, the other coordinates in that prefix are independent and
uniform by interpolation. Thus each term has its product-law expectation,
and since $C$ is even, the absolute $C$th moments agree.

One factor of $\rho^{|\xi|}$ comes from $G$ and the other from $T_\rho$.
Parseval and H\"older therefore give
\[
 \|G\|_2^2=\E[w\,(T_\rho G)(V)\mid E]
 \le 2(\E[w\mid E])^{1-1/C}\|G\|_2 ,
\]
where the factor $2$ comes from $w\le2^C$. Completing $I$ to a prefix
and averaging gives $\E[w\mid E]\le2\cdot3^{2r}$, hence
$\|G\|_2\le4\cdot3^{2r}$.

In particular this bounds $\|G_\varnothing\|_2$. Since $|\xi|\le2r$,
removing the factors $\rho^{|\xi|}$ increases its squared norm by
at most $\rho^{-4r}$. Thus ranks $1$ through $C$ in \eqref{mix}
contribute at most
\[
 16\sum_{r=1}^C \left(\frac{3^4}{q\rho^4}\right)^r
                 =O(C^4/q)=o(1).
\]
Rank zero forces $h=0$ by Lemma~\ref{rank}. Together with the
high-rank estimate and Cauchy--Schwarz, this proves the lemma.
\end{proof}

\section{Constructing the two partitions}\label{app:parts}
Both partitions in Section~\ref{sec:partners} use the maximal-restriction
argument of~\cite[Lemma~5]{gpw}. Let $P$ be uniform on a residue fiber,
let $S$ be a subset, and fix $\alpha>1$ and $0<\varepsilon<1$. While
$P(S)\ge\varepsilon$, choose an extension $H$ fixing as many
additional coordinates $t$ as possible subject to
$P(S\mid H)\ge\alpha^t P(S)$. The empty extension qualifies,
and $t\le\log_\alpha(1/\varepsilon)$. Record $S\cap H$ as one
piece, remove it from $S$, and repeat.

For each piece, let $S$ denote the remainder just before its removal.
The uniform law $\mu$ on the piece satisfies
$\mu\le\varepsilon^{-1}P(\,\cdot\mid H)$ since $P(S\mid H)\ge\varepsilon$.
If a further extension $J$ costs $s>0$, the maximality of $t$ gives
\[
    \mu(J)=P(J\mid H)\frac{P(S\mid J)}{P(S\mid H)}
                   \le\alpha^s P(J\mid H).
\]

First take $\alpha=2$ and $\varepsilon=2^{-C}$ in every message
class. There are at most $2^{C/2}$ classes, so the total remainder
has probability at most $2^{-C/2}$. Each resulting fiber fixes at
most $C$ coordinates and $\nu\le2^C P_0$. Next apply the rule to the
first piece with $P=P_0$, $\alpha=2^{1/\sqrt k}$ and
$\varepsilon=2^{-2C}$. Its remainder has $\nu$-mass at most
$2^C\varepsilon=2^{-C}$. The new fiber fixes at most $2C\sqrt k$
extra coordinates and its bound for $s\le3C$ is $\alpha^{3C}=K$.

It remains to bound the mass lost to partner collisions.
A degree-$e$ irreducible factor defines a single closed point. A uniform
$g\in\gl$ sends this point to any specified point with probability at most $e/q$.
Rational points have orbit size $q+1$. For $e>1$, at most $e$
translations send a root into a given conjugacy class, so the
orbit has size at least $q/e$. The same holds for $g^{-1}$.
Before transport the first moduli have total degree at most $C$ and
the second fiber's moduli have total degree at most $C+2C\sqrt k$.
Both are fixed independently of $g$. A union bound over their factors
therefore gives collision probability at most $C(C+2C\sqrt k)/q$
for each piece. Averaging with the original piece weights and
including the remainder yields
\[
        \E_g[1-\|\nu_g\|_1]\le 2^{-C}+C(C+2C\sqrt k)/q=o(1).
\]


\begin{thebibliography}{BCWdW01}
\raggedright
\bibitem[Aar04]{aar} Scott Aaronson.
\href{https://arxiv.org/pdf/quant-ph/0402095v1\#page=13}{Limitations of quantum advice and one-way communication}.
arXiv:quant-ph/0402095, 2004. Published in \emph{Theory of Computing}, 1(1):1--28, 2005.
\bibitem[BJK04]{bjk} Ziv Bar-Yossef, T. S. Jayram, and Iordanis Kerenidis.
\href{https://doi.org/10.1137/060651835}{Exponential separation of quantum and classical one-way communication complexity}.
STOC, 2004. Journal version, \emph{SIAM J. Comput.} 38 (2008).
\bibitem[BCWdW01]{bcwdw} Harry Buhrman, Richard Cleve, John Watrous, and Ronald de Wolf.
\href{https://arxiv.org/pdf/quant-ph/0102001\#page=3}{Quantum fingerprinting}.
\emph{Phys. Rev. Lett.} 87 (2001), 167902.
\bibitem[Buh26]{buh} Rares Buhai.
\href{https://github.com/raresbuhai/sos-lean/blob/5a99d854396fd0c28fbf8af0346983e46400f655/SumOfSquares/Toolkit/Product/Hypercontractivity.lean}{SumOfSquares, hypercontractivity on finite product spaces}.
Lean library, revision 5a99d85, 2026.
\bibitem[Elk02]{elk} Noam D. Elkies.
\href{https://nyjm.albany.edu/j/2002/8-5.pdf\#page=6}{On finite sequences satisfying linear recursions}.
\emph{New York J. Math.} 8 (2002), 85--97.
\bibitem[Gav26a]{gav2} Dmytro Gavinsky.
\href{https://arxiv.org/abs/2608.18784}{On the quantum communication complexity of total functions}.
arXiv:2608.18784, 2026.
\bibitem[Gav26b]{gav1} Dmytro Gavinsky.
\href{https://arxiv.org/abs/2611.07318}{Asymptotic advantage of quantum one-way and SMP communication for total functions}.
arXiv:2611.07318, 2026.
\bibitem[GKK+08]{gkkrw} D. Gavinsky, J. Kempe, I. Kerenidis, R. Raz, and R. de Wolf.
\href{https://doi.org/10.1137/070706550}{Exponential separation for one-way quantum communication complexity, with applications to cryptography}.
\emph{SIAM J. Comput.} 38 (2008), 1695--1708.
\bibitem[GPW17]{gpw} Mika G\"o\"os, Toniann Pitassi, and Thomas Watson.
\href{https://arxiv.org/pdf/1703.07666\#page=6}{Query-to-communication lifting for BPP}.
FOCS, 2017.
\bibitem[Kla00]{kla} Hartmut Klauck.
\href{https://www.hklauck.com/stoc00.pdf\#page=3}{On quantum and probabilistic communication: Las Vegas and one-way protocols}.
In \emph{Proceedings of STOC}, 2000.
\bibitem[KLM26]{klm} Nathan Keller, Noam Lifshitz, and Omri Marcus.
\href{https://arxiv.org/pdf/2307.01356v2\#page=18}{Sharp hypercontractivity for global functions}.
\emph{J. Eur. Math. Soc.}, online 2026. \href{https://doi.org/10.4171/JEMS/1762}{doi:10.4171/JEMS/1762}.
\end{thebibliography}
\end{document}